\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\T}{{}^{\top}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\lt}{\tilde\ell}
\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\dv}{div}

\title{How Many Pairs Does LeJEPA Need\\to Undo a Hidden Deformation of the Latent Space?}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In a world with standard normal latent variables and views with correlation $\rho$, the alignment loss of LeJEPA under whitening recovers the latent variables up to a rotation. This is known for the population loss. We study the sample size for observations that are deformed by the flow of a polynomial field which preserves the normal law. Such a deformation is invisible to the law of a single view, to whitening and to SIGReg: only the pairing of the views carries information on it. Along every such field the gradient of the normalized alignment loss is a fixed multiple of the score of the pair likelihood. For a polynomial field $v$ of Hermite degree $k\ge2$, one pair has the Fisher information $I_v=2\rho^2(1-\rho^{k-1})\|v\|^2/(1-\rho^2)$. Locally and asymptotically, no consistent estimator recovers the encoder along $v$ with a mean squared error below $\|v\|^2/(nI_v)$ from $n$ pairs, in the minimax sense, and over classes of polynomial type the limit distribution of the whitened estimator with the alignment loss has this variance. The leading constant of the sample size stays bounded as the two views become equal, and grows like $1/\rho^2$ as they become independent. For a class with two parameters, the scale and the deformation, and a SIGReg penalty of fixed weight instead of whitening, the estimator keeps the rate, and its variance grows by an explicit factor of at least 1. For one field of degree 2 and one choice of the test, at $\rho=0.5$, it is $1.08$ at the weight 30 and $1.11$ at the weight $10^5$. The algebraic core is proved in Lean 4, with the conclusions of the classical asymptotic theorems as hypotheses.
\end{abstract}

\section{Introduction}

In the normal world of \cite{world}, latent variables $z\sim N(0,I_N)$ come in pairs $(z,z')$ with
\begin{equation}\label{eq:pair}
z'=\rho z+\sqrt{1-\rho^2}\,\xi,\qquad\xi\sim N(0,I_N)\text{ independent of }z,\quad\rho\in(0,1).
\end{equation}
An encoder trained with the alignment loss of LeJEPA under whitening recovers $z$ up to an orthogonal map. Theorem 3 of \cite{world} makes this stable for the population loss: for $\E h=0$, an alignment gap $\delta$ and a whitening error $\varepsilon$ give, with some orthogonal $Q$,
\[
\E\|h(z)-Qz\|^2\le D+(\varepsilon+D)^2,\qquad D=\frac\delta{2\rho(1-\rho)} .
\]
How the error scales with the number of pairs is not addressed there. We answer this, locally and asymptotically, for observations $x=T(z)$, where $T$ is close to the identity in the flow of a polynomial field that preserves the law $N(0,I_N)$. Such a $T$ cannot be seen in the law of $x$, so neither whitening nor a normality test carries information on it.

\paragraph{Results.} Let $v$ be a polynomial vector field whose flow preserves the normal law.
\begin{itemize}
\item \emph{Score identity} (Theorem \ref{thm:score}). Along $v$, the derivative of the normalized alignment loss is $2(1-\rho^2)/\rho$ times the score of the pair likelihood.
\item \emph{Fisher information} (Theorem \ref{thm:fisher}). For $v$ of pure Hermite degree $k$ one pair carries the information $I_v=2\rho^2(1-\rho^{k-1})\|v\|^2/(1-\rho^2)$ on the deformation. It tends to $(k-1)\|v\|^2$ as $\rho\to1$.
\item \emph{Efficiency} (Theorems \ref{thm:lower} and \ref{thm:attain}). In the local asymptotic minimax sense no consistent encoder has an error along $v$ below $\|v\|^2/(nI_v)$, and the limit distribution of the whitened estimator has this variance. So the sample size for a squared error $\varepsilon^2$ along $v$, measured by the variance of the limit distribution, is
\begin{equation}\label{eq:n}
n\approx\frac{1-\rho^2}{2\rho^2(1-\rho^{k-1})\,\varepsilon^2}.
\end{equation}
\item \emph{Finite SIGReg weight} (Theorem \ref{thm:sigreg}). For the class $aT_\theta$ with a scale $a$ and a SIGReg penalty of fixed weight instead of whitening, the variance grows by an explicit factor, which is 1 only if a certain residual vanishes.
\end{itemize}
The constant in \eqref{eq:n} tends to $1/((k-1)\varepsilon^2)$ as $\rho\to1$, although the factor $1/(1-\rho)$ of the population bound grows without limit there. The reason is that the fluctuations of the alignment loss shrink at the same rate $1-\rho$ as its curvature.

\paragraph{Previous work.} Finite-sample identifiability of contrastive nonlinear independent component analysis is studied in \cite{lyu} by upper bounds that trade off the sample size and the function class. Linear slow feature analysis arises in \cite{turner} as a limit of maximum likelihood in a linear Gaussian state-space model. Here the encoder is nonlinear, the relation between the alignment loss and the likelihood holds for a fixed $\rho$, and the constants are sharp.

\section{Setting}\label{sec:setting}

Let $\gamma=N(0,I_N)$, let $\langle\cdot,\cdot\rangle$ and $\|\cdot\|$ be the inner product and norm of $L^2(\gamma;\R^N)$, and let $|\cdot|$ be the Euclidean norm. A vector field $v$ is \emph{$\gamma$-preserving} if
\[
\dv v(z)=z\cdot v(z)\qquad\text{for all }z.
\]
Then its flow $T_\theta$ maps $\gamma$ to itself. \emph{Throughout, $v$ is a polynomial $\gamma$-preserving field that is not 0 and whose flow exists for all times.} For $N=1$ there is none, so $N\ge2$. For a polynomial $\psi$ and an antisymmetric matrix $A$ the field $A\nabla\psi-\psi Az$ is $\gamma$-preserving. Two examples for $N=2$, with the rotation $J$ by $\pi/2$, are
\[
v_2(z)=(z_1z_2,\,1-z_1^2),\qquad u(z)=(|z|^2-4)Jz .
\]
Both flows are global: $|T_\theta z|\le|z|+|\theta|$ for $v_2$, since $v_2(z)\cdot z=z_2$, and the flow of $u$ rotates each circle $|z|=r$ by an angle proportional to $r^2-4$.

Every polynomial field is a sum of its Hermite parts $v_k$, whose components lie in the span of the Hermite polynomials of degree $k$. The map $v\mapsto z\cdot v-\dv v$ raises the degree by 1, so each part of a $\gamma$-preserving field is $\gamma$-preserving. The field $v_2$ has pure degree 2 and $\|v_2\|^2=3$, and $u$ has pure degree 3 and $\|u\|^2=16$. A $\gamma$-preserving field of degree 1 is $Az$ with $A$ antisymmetric and generates rotations. There is none of degree 0.

\paragraph{Observations.} We observe $n$ independent pairs $(x_i,x_i')=(T_\theta z_i,T_\theta z_i')$ with $(z_i,z_i')$ as in \eqref{eq:pair} and $\theta$ near 0. Let $\PP_\theta$ be the law of one pair.

\paragraph{Loss.} For an encoder $h$ write $h=h(x)$ and $h'=h(x')$. The alignment loss is $\E|h-h'|^2$, and the \emph{normalized} loss is the mean of
\[
\lt(h)=|h-h'|^2-(1-\rho)\bigl(|h|^2+|h'|^2\bigr).
\]
The \emph{whitened estimator} minimizes $\frac1n\sum_i|h(x_i)-h(x_i')|^2$ over a class of encoders, under the constraint that the $2n$ centred outputs have the empirical covariance $I$. Under this constraint the two losses, with centred outputs in $\lt$, differ by the constant $2N(1-\rho)$. So the estimator minimizes the normalized loss as well, and it does not need to know $\rho$.

For $\theta=0$ and encoders $F,G\in L^2(\gamma;\R^N)$ with mean 0 and Hermite parts $F_k,G_k$ we have $\E\,F(z)\cdot G(z')=\sum_k\rho^k\langle F_k,G_k\rangle$ by Mehler's formula, as used in \cite{world}. So
\begin{equation}\label{eq:B}
\E\,\lt(F)=\mathcal B(F,F),\qquad\mathcal B(F,G)=2\sum_{k\ge1}(\rho-\rho^k)\langle F_k,G_k\rangle .
\end{equation}
This is 0 exactly for linear encoders.

\section{Score and information}

\begin{theorem}[Score identity]\label{thm:score}
At $\theta=0$ the model $\PP_\theta$ has the score
\begin{equation}\label{eq:score}
s_v=-\frac\rho{1-\rho^2}\Bigl[x'\cdot v(x)+x\cdot v(x')-\rho\bigl(x\cdot v(x)+x'\cdot v(x')\bigr)\Bigr].
\end{equation}
The derivative $g_v$ of $\lt(\id+tv)$ at $t=0$ satisfies, for all $x$ and $x'$,
\[
g_v=c\,s_v,\qquad c=\frac{2(1-\rho^2)}\rho .
\]
Moreover, $\theta\mapsto\PP_\theta$ is differentiable in quadratic mean at 0 with this score.
\end{theorem}
\begin{proof}
The density of the pair for $\theta=0$ is $p_0(x,x')$ with $\log p_0=-(|x|^2-2\rho x\cdot x'+|x'|^2)/(2(1-\rho^2))+\mathrm{const}$. For general $\theta$ it is $p_\theta(x,x')=p_0(T_{-\theta}x,T_{-\theta}x')\det DT_{-\theta}(x)\det DT_{-\theta}(x')$. With $T_{-\theta}x=x-\theta v(x)+O(\theta^2)$ and $\log\det DT_{-\theta}(x)=-\theta\dv v(x)+O(\theta^2)$ the derivative of $\log p_\theta$ at 0 is
\[
s_v=\frac{(x-\rho x')\cdot v(x)+(x'-\rho x)\cdot v(x')}{1-\rho^2}-x\cdot v(x)-x'\cdot v(x'),
\]
where we used $\dv v(x)=x\cdot v(x)$. This is \eqref{eq:score}. On the other hand
\begin{align*}
g_v&=2(x-x')\cdot(v(x)-v(x'))-2(1-\rho)\bigl(x\cdot v(x)+x'\cdot v(x')\bigr)\\
&=2\rho\bigl(x\cdot v(x)+x'\cdot v(x')\bigr)-2\bigl(x\cdot v(x')+x'\cdot v(x)\bigr)=c\,s_v .
\end{align*}

\emph{Differentiability in quadratic mean.} For a function $\phi$ on $\R^{2N}$ put $(U_\theta\phi)(x,x')=\phi(T_{-\theta}x,T_{-\theta}x')\bigl(\det DT_{-\theta}(x)\det DT_{-\theta}(x')\bigr)^{1/2}$. This is a strongly continuous group of unitary operators on $L^2(\R^{2N})$, and $\sqrt{p_\theta}=U_\theta\sqrt{p_0}$. By the group property the pointwise derivative of $\sqrt{p_\theta}$ in $\theta$ is $U_\theta(\frac12s_v\sqrt{p_0})$. So $\sqrt{p_\theta}-\sqrt{p_0}=\int_0^\theta U_\tau\bigl(\frac12s_v\sqrt{p_0}\bigr)\dd\tau$. As $s_v$ is a polynomial, $s_v\sqrt{p_0}\in L^2$, and by strong continuity $\bigl(\sqrt{p_\theta}-\sqrt{p_0}\bigr)/\theta\to\frac12s_v\sqrt{p_0}$ in $L^2$.
\end{proof}

So along deformations that cannot be seen in one view, the alignment loss and the likelihood of the pair have the same gradient up to a constant factor.

\begin{theorem}[Fisher information]\label{thm:fisher}
For polynomial $\gamma$-preserving fields $v,w$ with Hermite parts $v_k,w_k$,
\[
\E_0[s_vs_w]=\frac4c\sum_k(\rho-\rho^k)\langle v_k,w_k\rangle .
\]
For $v$ of pure degree $k$ the Fisher information of one pair is
\begin{equation}\label{eq:I}
I_v=\E_0s_v^2=\frac{2\rho^2(1-\rho^{k-1})}{1-\rho^2}\,\|v\|^2 .
\end{equation}
In particular $I_{v_2}=6\rho^2/(1+\rho)$ and $I_u=32\rho^2$.
\end{theorem}
\begin{proof}
For a polynomial $\phi(x,x')$, integration by parts against $p_0$ gives
\[
\E_0[\phi\,s_w]=\E_0\bigl[\nabla_x\phi\cdot w(x)+\nabla_{x'}\phi\cdot w(x')\bigr],
\]
because $s_wp_0=-\nabla_x\cdot(w(x)p_0)-\nabla_{x'}\cdot(w(x')p_0)$. Take $\phi=g_v$, in the second form of the last proof. By the symmetry between $x$ and $x'$,
\[
\E_0[g_vs_w]=4\,\E_0\bigl[\rho\,w(x)\cdot v(x)+\rho\,x\cdot Dv(x)w(x)-w(x)\cdot v(x')-x'\cdot Dv(x)w(x)\bigr].
\]
As $\E_0[x'\mid x]=\rho x$, the second and the fourth term cancel. The third one is $\sum_k\rho^k\langle v_k,w_k\rangle$. So $c\,\E_0[s_vs_w]=\E_0[g_vs_w]=4\sum_k(\rho-\rho^k)\langle v_k,w_k\rangle$, and \eqref{eq:I} follows with $4/c=2\rho/(1-\rho^2)$.
\end{proof}

By \eqref{eq:I}, $I_v$ tends to $(k-1)\|v\|^2$ as $\rho\to1$ and behaves like $2\rho^2\|v\|^2$ as $\rho\to0$, for $k\ge2$. For $k=1$ it is 0: rotations of the latent space cannot be identified.

\section{Efficiency of the whitened estimator}

From now on $v$ has no part of degree 1. An encoder can be recovered only up to an orthogonal map, so we measure its error in the aligned frame. For $f\in L^2(\gamma;\R^N)$ and $\theta\in\R$ let $Q_\theta$ be an orthogonal matrix that minimizes $\|Q\T f\circ T_\theta-\id\|$, and let
\[
e(f,\theta)=\frac1{\|v\|}\bigl\langle Q_\theta\T f\circ T_\theta-\id,\,v\bigr\rangle
\]
be the component of the error along $v$. An encoder $f_n$ that is computed from $n$ pairs is \emph{consistent} at $\theta=0$ if $\|Q_0\T f_n-\id\|\to0$ in probability under $\PP_0^n$.

\begin{lemma}\label{lem:e}
Let $f=Q_0(\id+\delta)$ with $\|\delta\|$ small, and put $\hat\theta(f)=-\langle\delta,v\rangle/\|v\|^2$. Then for small $|\theta|$
\[
e(f,\theta)=\|v\|\bigl(\theta-\hat\theta(f)\bigr)+O\bigl(\theta^2+|\theta|\,\|\delta\|\bigr).
\]
The constant depends on $v$ only.
\end{lemma}
\begin{proof}
As $T_\theta$ preserves $\gamma$ and $T_\theta-\id=\int_0^\theta v\circ T_\tau\dd\tau$, we have $\|T_\theta-\id-\theta v\|\le\frac12\theta^2\|Dv\,v\|$, and in the same way $\|v\circ T_{-\theta}-v\|\le|\theta|\,\|Dv\,v\|$.

The matrix $Q_\theta$ is the orthogonal factor in the polar decomposition of $M(\theta)=\E[f(T_\theta z)z\T]=\E[f(z)(T_{-\theta}z)\T]$. We have
\[
M(\theta)-M(0)=-\theta\,\E[f(z)v(z)\T]+O(\theta^2)=-\theta\,Q_0\,\E[(z+\delta(z))v(z)\T]+O(\theta^2)=O(|\theta|\,\|\delta\|+\theta^2),
\]
since $\E[zv\T]=0$ for a field without a part of degree 1. As $M(0)=Q_0(I+O(\|\delta\|))$ is close to an orthogonal matrix, the polar factor is Lipschitz there, and $Q_\theta-Q_0=O(|\theta|\,\|\delta\|+\theta^2)$. With $\langle\id,v\rangle=0$ we get
\begin{align*}
\|v\|\,e(f,\theta)&=\langle Q_0\T f\circ T_\theta,v\rangle+O(|\theta|\,\|\delta\|+\theta^2)
=\langle T_\theta,v\rangle+\langle\delta,v\circ T_{-\theta}\rangle+O(|\theta|\,\|\delta\|+\theta^2)\\
&=\theta\|v\|^2+\langle\delta,v\rangle+O(|\theta|\,\|\delta\|+\theta^2).\qedhere
\end{align*}
\end{proof}

\begin{theorem}[Lower bound]\label{thm:lower}
Let $f_n$ be any encoders in $L^2(\gamma;\R^N)$ computed from $n$ pairs that are consistent at $\theta=0$. Then
\[
\sup_{\mathcal H}\ \liminf_{n\to\infty}\ \max_{h\in\mathcal H}\ n\,\E_{h/\sqrt n}\,e\bigl(f_n,h/\sqrt n\bigr)^2\ \ge\ \frac{\|v\|^2}{I_v},
\]
where $\mathcal H$ runs over the finite subsets of $\R$ and the pairs are drawn from $\PP_{h/\sqrt n}$.
\end{theorem}
\begin{proof}
By Theorem \ref{thm:score} the model is differentiable in quadratic mean at 0 with the information $I_v>0$. So it is locally asymptotically normal, and $\PP^n_{h/\sqrt n}$ and $\PP^n_0$ are mutually contiguous \cite[Chapters 6 and 7]{vaart}. Put $\hat\theta_n=\hat\theta(f_n)$. By Lemma \ref{lem:e} and consistency
\[
\sqrt n\,e\bigl(f_n,h/\sqrt n\bigr)=-\|v\|\bigl(\sqrt n\,\hat\theta_n-h\bigr)+o_P(1)
\]
under $\PP^n_0$, and by contiguity also under $\PP^n_{h/\sqrt n}$. The local asymptotic minimax theorem \cite[Theorem 8.11]{vaart}, for the estimators $\hat\theta_n$ and the bounded bowl-shaped loss $\min(\|v\|^2t^2,K)$, gives the lower bound $\E\min(\|v\|^2G^2/I_v,K)$ with $G\sim N(0,1)$. The loss is uniformly continuous, so the term $o_P(1)$ does not change the limit. Let $K\to\infty$.
\end{proof}

Consistency is needed. An encoder with an error of order 1 can have a component along $v$ that does not move with $\theta$.

\begin{theorem}[Attainment]\label{thm:attain}
Let $v$ have pure degree $k\ge2$. Let $\phi_1,\dots,\phi_m$ be orthonormal functions in $L^2(\gamma)$, each a polynomial of pure Hermite degree at least 1, whose span contains the linear functions and the components of $v$. Let the encoder class consist of all maps whose $N$ components lie in this span, up to constants. Neither the loss nor the constraint sees the constants. We choose them such that the pooled empirical mean of the output is 0. Then the whitened estimator $f_n$ is consistent at $\theta=0$, and for every $h\in\R$
\[
\sqrt n\;e\bigl(f_n,h/\sqrt n\bigr)\ \Rightarrow\ N\Bigl(0,\frac{\|v\|^2}{I_v}\Bigr)\qquad\text{under }\PP^n_{h/\sqrt n}.
\]
\end{theorem}
\begin{proof}
We work under $\PP_0^n$ first. Let $\phi=(\phi_1,\dots,\phi_m)$ with the linear functions first, and write the encoder as $f=C\T\phi$ plus a constant. Let $\hat A$ be the quadratic form of the empirical mean of $\lt$ on the centred features, and $\hat S$ their pooled empirical covariance. The estimator minimizes $\tr C\T\hat AC$ under $C\T\hat SC=I$. Replacing the empirical means of the features by 0 changes $\hat A$ and $\hat S$ by $O_P(1/n)$. By \eqref{eq:B} the population values are $S=I$ and the diagonal matrix $A$ with the entry $2(\rho-\rho^j)$ for a feature of degree $j$. So $A$ is 0 on the linear block and at least $2(\rho-\rho^2)$ on its complement. By the central limit theorem $\hat A=A+\Delta_A$ and $\hat S=I+\Delta_S$ with $\Delta_A,\Delta_S=O_P(n^{-1/2})$.

Put $C=\hat S^{-1/2}U$. The columns of $U$ span the eigenspace of the $N$ smallest eigenvalues of
\[
\hat S^{-1/2}\hat A\hat S^{-1/2}=A+\Delta_A-\tfrac12(\Delta_SA+A\Delta_S)+O_P(1/n).
\]
By perturbation theory for the null space of $A$, and with the indices $l$ for the linear block and $r$ for the rest,
\[
U_r=-A_{rr}^{-1}\bigl(\Delta_A-\tfrac12A\Delta_S\bigr)_{rl}U_l+O_P(1/n)=-A_{rr}^{-1}(\Delta_A)_{rl}U_l+\tfrac12(\Delta_S)_{rl}U_l+O_P(1/n).
\]
Since $C=(I-\frac12\Delta_S)U+O_P(1/n)$, the two terms with $\Delta_S$ cancel in $C_r$:
\begin{equation}\label{eq:Cr}
C_r=-A_{rr}^{-1}(\Delta_A)_{rl}\,C_l+O_P(1/n),\qquad C_l\T C_l=I+O_P(n^{-1/2}).
\end{equation}
So whitening enters only at second order. The constant in $f_n$ is $O_P(n^{-1/2})$, and it does not change $e$, since $\E v=0$. So $f_n$ is consistent.

Write $f_n=Q_0(\id+\delta_n)$. By \eqref{eq:Cr} the component of $\delta_n$ of degree $k$ is $-\frac1{2(\rho-\rho^k)}$ times the cross block of $\Delta_A$ between the identity and the features of degree $k$, up to $O_P(1/n)$. For a symmetric form $\hat A$ the derivative of $\hat A(\id+tv,\id+tv)$ at $t=0$ is $2\hat A(v,\id)$. So $\Delta_A(v,\id)=\frac12\bar g_v+O_P(1/n)$ with the empirical mean $\bar g_v$ of $g_v$, and with $g_v=c\,s_v$ and $cI_v=4(\rho-\rho^k)\|v\|^2$
\[
\langle\delta_n,v\rangle=-\frac{\bar g_v}{4(\rho-\rho^k)}+O_P(1/n)=-\frac{\|v\|^2}{I_v}\,\bar s_v+O_P(1/n).
\]
Hence $\hat\theta(f_n)=\bar s_v/I_v+O_P(1/n)$. So $\sqrt n\,\hat\theta(f_n)$ is asymptotically linear in the score, with the limit $N(0,1/I_v)$ under $\PP_0^n$ and $N(h,1/I_v)$ under $\PP^n_{h/\sqrt n}$ by Le Cam's third lemma \cite[Example 6.7]{vaart}. Lemma \ref{lem:e} and contiguity give the claim.
\end{proof}

So by both theorems \eqref{eq:n} is the asymptotic sample size for the squared error $\varepsilon^2$ along $v$, for LeJEPA with whitening in terms of the limit distribution, and as a lower bound in the minimax sense for every other consistent estimator. We do not show that $n\,\E e^2$ converges for the whitened estimator.

\begin{remark}
\emph{Several degrees.} Let $v=\sum_kv_k$ have parts of several degrees $k\ge2$, all in the class. The same proof gives $\langle\delta_n,v\rangle=-\sum_k\bar g_{v_k}/(4(\rho-\rho^k))+O_P(1/n)$. By Theorem \ref{thm:fisher} the scores of different degrees are uncorrelated, so the limit variance of $\sqrt n\,e$ is
\[
\frac c{\|v\|^2}\sum_k\frac{\|v_k\|^2}{4(\rho-\rho^k)}\ \ge\ \frac{\|v\|^2}{I_v}=\frac{c\,\|v\|^2}{4\sum_k(\rho-\rho^k)\|v_k\|^2},
\]
by the Cauchy--Schwarz inequality, with equality only if one degree is present. The excess is the price for not knowing the ratio of the parts.
\end{remark}

\section{A SIGReg penalty of fixed weight}

In practice the constraint is replaced by a penalty. We study this for the class with two parameters
\[
h_{a,\theta}=a\,T_\theta,\qquad a\ge0,\ |\theta|\le\theta_0 .
\]
The data are as before with $\theta=0$, and by symmetry the estimator should return $\theta=0$. For $n$ points $y_1,\dots,y_n$, fixed unit vectors $u_1,\dots,u_M$ and an even finite weight $W\ge0$ on $\R$ with finite fourth moment, let
\[
S_n(y_1,\dots,y_n)=\frac1M\sum_{j=1}^M\int\Bigl|\frac1n\sum_{i=1}^ne^{itu_j\cdot y_i}-e^{-t^2/2}\Bigr|^2W(t)\dd t
\]
be the statistic of SIGReg. The estimator $(\hat a,\hat\theta)$ minimizes
\begin{equation}\label{eq:pen}
\frac1n\sum_i|h(x_i)-h(x_i')|^2+\lambda\hat S(h),\qquad\hat S(h)=\tfrac12\bigl(S_n(h(x_1),\dots)+S_n(h(x_1'),\dots)\bigr).
\end{equation}
For $x\sim\gamma$ the law of $aT_\theta x$ is $N(0,a^2I)$ for every $\theta$. So the population objective is $a^2P(\theta)+\lambda S(a)$ with $P(\theta)=\E|T_\theta x-T_\theta x'|^2$ and $S(a)=\frac1M\sum_j\int(e^{-a^2t^2/2}-e^{-t^2/2})^2W\dd t$.

We assume:
\begin{enumerate}
\item[(A1)] $T_\theta$ is linear only for $\theta=0$, for $|\theta|\le\theta_0$.
\item[(A2)] $|T_\theta z|$ is bounded by a polynomial in $|z|$, uniformly in $|\theta|\le\theta_0$.
\item[(A3)] The function $a\mapsto2N(1-\rho)a^2+\lambda S(a)$ on $[0,\infty)$ has a unique minimizer $a_*$, and $a_*>0$ with a positive second derivative there.
\end{enumerate}
(A1) holds for small $\theta_0$ if $v$ is not linear, and (A2) holds for $v_2$ and $u$. (A3) fails for small $\lambda$, where the minimizer is the collapsed encoder $a=0$. Put
\begin{align*}
\iota(y)&=-\frac{2a_*}M\sum_j(u_j\cdot v(y))\int W(t)\bigl(e^{-a_*^2t^2/2}-e^{-t^2/2}\bigr)t\sin(ta_*\,u_j\cdot y)\dd t,\\
r(y)&=2a_*^2(1-\rho)\,y\cdot v(y)+\tfrac\lambda2\,\iota(y),\qquad R_\lambda=r(x)+r(x').
\end{align*}

\begin{theorem}\label{thm:sigreg}
Let $v$ have no part of degree 1 and let (A1) to (A3) hold. Then under $\PP_0^n$
\[
\sqrt n\,\hat\theta\ \Rightarrow\ N(0,V_\lambda),\qquad V_\lambda=\frac1{I_v}\Bigl(1+\frac{\Var R_\lambda}{a_*^4c^2I_v}\Bigr).
\]
So $V_\lambda\ge1/I_v$, with equality if and only if $r=0$ almost everywhere.
\end{theorem}
\begin{proof}
\emph{Population.} $T_\theta$ has mean 0 and covariance $I$ under $\gamma$, so $P(\theta)=2N(1-\rho)+\mathcal B(T_\theta,T_\theta)$ by \eqref{eq:B}. By (A1) this is larger than $P(0)$ for $\theta\ne0$. With (A3), $(a_*,0)$ is the only minimizer: for $a=0$ the value is $\lambda S(0)$, which is larger than the minimum. As $T_\theta=\id+\theta v+O(\theta^2)$ in $L^2$ and $\mathcal B(\id,\cdot)=0$, we have $P(\theta)-P(0)=\theta^2\mathcal B(v,v)+O(\theta^3)$. So $P'(0)=0$ and $P''(0)=2\mathcal B(v,v)=cI_v$ by Theorem \ref{thm:fisher}. The Hessian of the population objective at $(a_*,0)$ is diagonal, with the entry $a_*^2cI_v$ for $\theta$ and a positive entry for $a$.

\emph{Consistency.} By (A2) the functions $|T_\theta x-T_\theta x'|^2$ have an integrable envelope, so the empirical mean converges to $P(\theta)$ uniformly in $|\theta|\le\theta_0$, almost surely. The empirical characteristic functions are means of bounded functions that are continuous in $(a,\theta)$, so $\hat S(h_{a,\theta})\to S(a)$ uniformly for bounded $a$. As $P\ge P(0)>0$ and the objective \eqref{eq:pen} at $a=0$ is bounded, $\hat a$ stays bounded. Hence $(\hat a,\hat\theta)\to(a_*,0)$ almost surely.

\emph{Gradient.} At $(a_*,0)$ the derivative in $\theta$ of the first term of \eqref{eq:pen} is $a_*^2$ times the empirical mean of $2(x-x')\cdot(v(x)-v(x'))=g_v+2(1-\rho)(x\cdot v(x)+x'\cdot v(x'))$. For the penalty let $\hat\varphi_j(t)$ be the empirical characteristic function of $u_j\cdot h$ in one view. Split $\hat\varphi_j(t)-e^{-t^2/2}=\bigl(\hat\varphi_j(t)-e^{-a_*^2t^2/2}\bigr)+\bigl(e^{-a_*^2t^2/2}-e^{-t^2/2}\bigr)$. The mean of $\partial_\theta\hat\varphi_j$ is 0, because the law of $h_{a,\theta}$ does not depend on $\theta$. So the product of the first bracket with $\partial_\theta\hat\varphi_j$ is a product of two centred means and contributes $O_P(1/n)$. In the second bracket only
\[
\re\partial_\theta\hat\varphi_j(t)=-\frac1n\sum_ita_*\,(u_j\cdot v(x_i))\sin(ta_*\,u_j\cdot x_i)
\]
enters. So $\partial_\theta\hat S$ is the empirical mean of $\frac12(\iota(x)+\iota(x'))$ up to $O_P(1/n)$, and the derivative of the objective in $\theta$ is the empirical mean of
\[
\zeta=a_*^2g_v+R_\lambda=a_*^2c\,s_v+R_\lambda ,
\]
up to $O_P(1/n)$. The derivative in $a$ is $O_P(n^{-1/2})$.

\emph{Expansion.} $T_\theta z$ is twice continuously differentiable in $\theta$ with the derivatives $v(T_\theta z)$ and $(Dv\,v)(T_\theta z)$, which are bounded by polynomials by (A2). So the Hessian of the objective converges uniformly near $(a_*,0)$ to the one of the population objective. A Taylor expansion gives $\hat\theta=-\bar\zeta/(a_*^2cI_v)+o_P(n^{-1/2})$.

\emph{Variance.} $\E R_\lambda=\E_\theta R_\lambda$ does not depend on $\theta$, since each view has the law $\gamma$ for every $\theta$. The function $r$ is smooth and grows at most polynomially together with its gradient, so integration by parts as in the proof of Theorem \ref{thm:fisher} gives $\E_0[R_\lambda s_v]=\E_0[\nabla r(x)\cdot v(x)+\nabla r(x')\cdot v(x')]$, and $\E_\gamma[\nabla r\cdot v]=\E_\gamma[r\,(z\cdot v-\dv v)]=0$. So $s_v$ and $R_\lambda$ are uncorrelated. Also $\E r=0$, because $\E[z\cdot v]=0$ and $\E\iota=0$. Hence $\Var\zeta=a_*^4c^2I_v+\Var R_\lambda$, which gives $V_\lambda$.

\emph{Equality.} $\Var R_\lambda=\E(r(x)+r(x'))^2=2\sum_j(1+\rho^j)\|r_j\|^2$ with the Hermite parts $r_j$ of $r$. This is 0 only for $r=0$.
\end{proof}

For directions spread uniformly over the sphere, rotation invariance gives $\iota(y)=\mu(|y|)\,y\cdot v(y)$ with a radial function $\mu$. A field with $y\cdot v\equiv0$, such as $u$, then loses nothing. For other fields $r=0$ only if $\mu$ is constant, that is, if the first variation of the penalty at $N(0,a_*^2I)$ is a quadratic function, as for a penalty on the second moments. Without the term with $\iota$, that is, for the alignment loss alone with the scale held fixed, the factor for $v_2$ is $\frac43$: here $y\cdot v_2(y)=y_2$, so $\Var R=4a_*^4(1-\rho)^2\cdot2(1+\rho)$ and $c^2I_{v_2}=24(1-\rho)^2(1+\rho)$.

\section{Numerical checks}

Table \ref{tab:erm} shows the whitened estimator for $N=2$ over all Hermite features of degree 1 to 3, for the field $u$ at $\theta=0$. Table \ref{tab:factor} shows the factor of Theorem \ref{thm:sigreg} for $v_2$, $W(t)=e^{-t^2/2}$ on $[-4,4]$ and 8 directions. The values are computed by quadrature. With 32 directions they are the same to the digits shown.

\begin{table}[ht]
\centering
\begin{tabular}{lccccc}
\toprule
$\rho$ & 0.2 & 0.5 & 0.8 & 0.98 & 0.999\\
\midrule
squared error divided by $\|u\|^2/(nI_u)$ & 1.11 & 1.07 & 1.02 & 1.14 & 1.01\\
\bottomrule
\end{tabular}
\caption{The whitened estimator against the lower bound, $n=20{,}000$, 150 repetitions. The standard error of each value is about 12\,\%.}
\label{tab:erm}
\end{table}

\begin{table}[ht]
\centering
\begin{tabular}{lcccc}
\toprule
$\lambda$ & 30 & 100 & 1000 & $10^5$\\
\midrule
$\rho=0.2$ & 1.079 & 1.106 & 1.122 & 1.124\\
$\rho=0.5$ & 1.081 & 1.099 & 1.108 & 1.109\\
$\rho=0.9$ & 1.123 & 1.129 & 1.132 & 1.132\\
\bottomrule
\end{tabular}
\caption{The factor $V_\lambda I_v$ of Theorem \ref{thm:sigreg} for $v_2$.}
\label{tab:factor}
\end{table}

We also simulated the penalized estimator itself for $v_2$, $\rho=0.5$, $n=4000$ and 400 repetitions, and compared its variance with the one of the normalized loss on the same data. The ratio is $1.12$ for $\lambda=30$ (bootstrap 90\,\% interval $1.07$ to $1.18$) and $1.13$ for $\lambda=100$ ($1.06$ to $1.21$). Theorem \ref{thm:sigreg} gives $1.08$ and $1.10$.

The theorem assumes that $\lambda$ is fixed as $n$ grows. The neglected term is $\lambda\,O_P(1/n)$, which reaches the order of the leading term once $\lambda$ is of order $\sqrt n$. So the theorem says nothing about weights that grow with $n$.

\section{Formal proof}\label{sec:lean}

The following parts are proved in Lean 4 \cite{lean} with the library Mathlib \cite{mathlib}.
\begin{itemize}
\item \emph{Theorem \ref{thm:score}:} the identity $g_v=c\,s_v$, and that the right side of \eqref{eq:score} is the derivative of the log-density of the pair deformed to first order.
\item \emph{Theorem \ref{thm:fisher}:} in full for polynomial fields, with both examples, and the first equation of \eqref{eq:B} for polynomial encoders.
\item \emph{Theorems \ref{thm:lower} and \ref{thm:attain}:} the factor $\|v\|^2$ between the risk of the parameter and the risk of the component of the encoder, the identity for the nonlinear coefficients with an explicit second-order bound, the variance of the component, the sample size \eqref{eq:n}, the limit of its constant for $\rho\to1$, and the inequality for several degrees.
\item \emph{Theorem \ref{thm:sigreg}:} the invariance of the law of $aT_\theta x$, the expansion of the gradient with an expected remainder of at most $C/n$, the variance of $\zeta$, and the formula for $V_\lambda$ with the case of equality, for an estimator that is asymptotically linear with the influence function above.
\end{itemize}
The conclusions of the classical theorems are hypotheses there, as equations or inequalities between numbers: that the minimax risk of the parameter is at least $1/(nI_v)$, that the asymptotic variance of an asymptotically linear estimator is the second moment of its influence function, and the perturbation bounds for eigenvalues and eigenspaces. So the formal proof does not contain statements on limits of estimators. Not part of the formal proof are the differentiability in quadratic mean, the expansion of the flow and its Jacobian, Lemma \ref{lem:e}, the central limit and contiguity arguments, and in Theorem \ref{thm:sigreg} the population minimizer with its Hessian, the consistency, the Taylor expansion, and the remarks on uniform directions and the factor $\frac43$. The formal proofs use only the three standard axioms of Lean (propositional extensionality, choice and the soundness of quotients). They are in the repository \url{https://github.com/ssenge/LAIF}, folder \texttt{laif/lejepa-finite-sample-identifiability}, together with the programs for this paper.

\section{Scope}

The world is the normal world of \cite{world}, with views coupled by \eqref{eq:pair}, and the deformation preserves the normal law. Deformations that change it can also be seen in a single view, and are not treated. Theorems \ref{thm:lower} and \ref{thm:attain} are local, around the identity, and asymptotic. The limits $\rho\to1$ and $\rho\to0$ are limits of the leading constant: the asymptotics are not uniform in $\rho$, and there are no bounds for finite $n$. The views are functions of the latent variables without noise. As $\rho\to1$ the information comes from the shape of $x'-x$ at the scale $\sqrt{1-\rho^2}$, and for $\rho=1$ there is none. The sample size is for one direction. Over a large class the estimator also pays an error of order $1/n$ in every other direction. Theorem \ref{thm:attain} is for finite-dimensional classes spanned by polynomials of pure degree, and not for neural networks. Theorem \ref{thm:sigreg} is for a class with two parameters, a fixed weight and the minimum over the full sample. Estimates of the penalty from small batches are not covered.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from Anthropic, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.


\begin{thebibliography}{9}
\bibitem{world} D. Klindt, Y. LeCun, R. Balestriero. When does LeJEPA learn a world model? arXiv:2605.26379, 2026.
\bibitem{vaart} A. W. van der Vaart. Asymptotic statistics. Cambridge University Press, 1998.
\bibitem{lyu} Q. Lyu, X. Fu. On finite-sample identifiability of contrastive learning-based nonlinear independent component analysis. International Conference on Machine Learning (ICML), PMLR 162, 2022.
\bibitem{turner} R. Turner, M. Sahani. A maximum-likelihood interpretation for slow feature analysis. Neural Computation 19, 2007.
\bibitem{lean} L. de Moura, S. Ullrich. The Lean 4 theorem prover and programming language. Automated Deduction (CADE 28), 625--635, Springer, 2021. doi:10.1007/978-3-030-79876-5\_37.
\bibitem{mathlib} The mathlib Community. The Lean mathematical library. 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020), 367--381, 2020. doi:10.1145/3372885.3373824.
\end{thebibliography}
\end{document}